\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,xcolor}
\usepackage[hmargin=1.08in,vmargin=1.02in]{geometry}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\pdftrailerid{}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\disc}{disc}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\lc}{lc}
\newcommand{\D}{\mathcal D}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\eqs}{\mathrel{\dot=}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks
\title{Discriminants and resultants of diagonal trace\\polynomials for boxed plane partitions}
\hypersetup{pdfauthor={Wen Zhang}}
\author{Wen Zhang (contributor)\\
\href{https://orcid.org/0009-0008-7484-6662}{ORCID: 0009-0008-7484-6662}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For each diagonal of an $a\times b\times c$ box we count plane partitions
by the sum on that diagonal. We give a recurrence for the absolute
discriminants and the resultants of neighboring diagonals, including two
families of resultants between boxes differing by one row. It computes
valuations at every prime without constructing the polynomials. For
$p>a+b$, the primes dividing each discriminant or each within-box
neighboring resultant are exactly those dividing the number of plane
partitions in the box. The proof uses a sharp multiplicity bound for
Schur polynomials evaluated at two repeated arguments. For a rectangle,
a shift by one accounts for every zero of an auxiliary polynomial.
Evaluation at a missing edge then relates the determinants for three
successive box sizes.
\end{abstract}

\section{The invariants of a box}
Fix positive integers $a,b,c$. A plane partition in the box is an
$a\times b$ array $\pi$ of integers in $[0,c]$, weakly decreasing along
rows and columns. Put $N=a+b$ and number diagonals from the upper right.
For $0\le j\le N$ define
\[
 P_{a,j}(q)=\sum_\pi q^{\sum_{v-u=b-j}\pi_{uv}},\qquad
 M_{a,b}=\prod_{u=1}^a\prod_{v=1}^b\frac{c+u+v-1}{u+v-1}.
\]
We suppress $b,c$ in $P_{a,j}$ and often write $P_j$ and $M=M_{a,b}$.
The main diagonal has index $b$. Both empty diagonals count every
array once, so $P_0=P_N=M$, by the box formula proved below.
We allow zero rows or columns in a box count, giving $1$.

For a $2\times2\times2$ box the three nonempty diagonals give
\[
 P_1=P_3=6+8q+6q^2,\qquad P_2=1+4q+10q^2+4q^3+q^4 .
\]
Here $M=20$, $\disc P_2=2^{12}\cdot5$ and
$|\Res(P_1,P_2)|=25600$. The equality $P_1=P_3$ illustrates why
the distance between diagonals matters.

Write $d_j=\deg P_j$, $A_j=P_j(0)$, $L_j=\lc P_j$. We use
\[
 D_j=|\disc P_j|\quad(1\le j<N),\qquad
 R_j=|\Res(P_j,P_{j+1})|\quad(0\le j<N).
\]
All discriminants and resultants use the original degrees, even
when we subsequently reduce modulo a prime. A linear polynomial has
discriminant $1$, and two nonzero constants have resultant $1$.
To pass from $a$ to $a+1$ rows we need just two more lists,
\[
 X_{a,j}=|\Res(P_{a,j},P_{a+1,j})|,\qquad
 Y_{a,j}=|\Res(P_{a,j},P_{a+1,j+1})|\qquad(0\le j\le N).
\]

\begin{theorem}[Recurrence for every prime]\label{rec}
All four lists consist of positive integers. Set $x_+=\max(x,0)$. Then
\begin{align}
 d_j&=c\big(\min(a,j)-(j-b)_+\big),\qquad L_j=A_{N-j},\nonumber\\
 A_j&=\begin{cases}M_{a,b-j}&j\le b,\\M_{j-b,b}&j>b.\end{cases}\label{ends}
\end{align}
Start with $P_{0,j}=1$ for $0\le j\le b$, so $X_{0,j}=Y_{0,j}=1$.
At each positive row count initialize
\[
 R_0=R_{N-1}=M^c,\qquad X_{a,0}=Y_{a,N}=1,\qquad
 Y_{a,0}=X_{a,N}=M^c .
\]
For $1\le j<N$ put $m=N-j$ and $d=d_j$. In increasing order of $j$ use
\begin{equation}\label{r}
 \frac{R_j}{R_{j-1}}=\left(\frac mj\right)^d
 \frac{L_j}{A_j}\left(\frac{X_{a-1,j}}{Y_{a-1,j-1}}\right)^2 .
\end{equation}
The data for the next row count and the discriminant follow from
\begin{align}
 X_{a,j}X_{a-1,j}&=\left(\frac j{a+c}\right)^d
 \frac{A_j}{M}R_{j-1}R_j,\label{x}\\
 Y_{a,j}Y_{a-1,j-1}&=\left(\frac m{a+c}\right)^d
 \frac{L_j}{M}R_{j-1}R_j,\label{y}\\
 (jm)^d R_{j-1}R_j&=M^2 A_jL_jD_j^2.\label{v}
\end{align}
Applying $v_p$ to these identities gives an exact recurrence for every
prime $p$, including $2$.
\end{theorem}

The last identity alone leaves two unknown lists. The first three
identities close the system because the two cross-box resultants on
the right of \eqref{r} are already known. At a fixed prime, division
by two in solving \eqref{v} is division of an even integer. The number
of entries to compute depends only on $a$ and $b$.

\begin{theorem}[Large primes]\label{bad}
For every prime $p>N$, every $1\le j<N$ and every $0\le i<N$,
\[
 p\mid D_j\quad\Longleftrightarrow\quad p\mid M
 \quad\Longleftrightarrow\quad p\mid R_i .
\]
In particular no prime greater than $a+b+c-1$ occurs in these lists.
\end{theorem}

Equal prime support allows unequal valuations. For $(a,b,c)=(2,2,3)$
the three discriminants have $5$-adic valuations $5,8,5$, while both
internal neighboring resultants have valuation $10$.
The strict inequality in Theorem~\ref{bad} matters. For $(1,2,2)$
the main trace is $1+2q+3q^2$ with discriminant $-8$, yet $3=N$ divides $M=6$.

\subsection*{Approach and related work}
Our starting point is the repeated-variable bialternant
\cite[Theorem 1.1]{GS}. For a rectangle its column exponents form two
intervals. A dependence among the rows at a root gives two polynomials.
Comparing the dependence at consecutive exponents produces a polynomial
of degree at most $N-2$. There are exactly $N-2$ consecutive pairs.
This first forces simplicity and then determines the polynomial up to
its leading coefficient. Its value at the right endpoint supplies the
factor $a+c$ in \eqref{x} and \eqref{y}.
The interpolation problems studied in connection with Erd\H{o}s
Problem \#931 \cite{Zhang} motivated this comparison of shifted
relations, which we prove here independently.

The weighted trace formula of Kamioka \cite[Theorem 9]{Kam} includes
a shape-dependent factor. Here each array has weight one before marking
a diagonal. The quadratic multiplicity profile in characteristic zero
is familiar from Toda theory \cite[Section 6]{CK}. We give a rank proof
that also works in positive characteristic and bounds the length of
the profile by the number of distinct parts.

There is a separate route to complex simplicity through the Jacobi
ensemble and Painlev\'e VI, detailed in Section~\ref{jac}. Parameter
and size shifts for related unitary averages are studied by Forrester
and Witte \cite[Proposition 4.1]{FW}. Discriminant products also arise
for other Painlev\'e families, for example the generalized Laguerre
polynomials of \cite[Conjecture 8.1]{CD}. We focus on the closed integer recurrence,
its valuations at all primes, the prime support and extreme differences,
and the sharp Schur bound including positive characteristic. We claim
no priority for complex simplicity, Toda identities or the local
relations between boxes. Section~\ref{fixed} explains their connection
with classical weight modifications. Equivalent formulations of the
arithmetic results may exist in other normalizations.

\section{How many consecutive specializations can vanish?}
Let $\lambda$ be a partition padded with zeros to length $N$.
Put $S=\{\lambda_i+N-i:1\le i\le N\}$ and
$F_j(q)=s_\lambda(1^{[N-j]},q^{[j]})$, where brackets indicate
repetitions. The number $k$ of distinct parts, counting zero if
present, is the number of maximal intervals of consecutive integers
in $S$. Indeed the successive gaps in descending order are
$1+\lambda_i-\lambda_{i+1}$.

\begin{theorem}\label{schur}
Work over an algebraically closed field of characteristic zero or of
characteristic $p$ with the members of $S$ pairwise distinct modulo $p$.
For $x\ne0$, suppose $u<j<v$ is a maximal run of vanishing entries
$F_j(x)$, with $F_u(x)F_v(x)\ne0$. Then
\[
 \ord_x F_j=(j-u)(v-j),\qquad
 v-u\le\min_{\substack{h\ge1\\x^h\ne1}}
 |\{s\in S:s+h\notin S\}|\le k .
\]
In particular every nonzero root has multiplicity at most
$\lfloor k^2/4\rfloor$, sharp as a function of $k$ alone.
\end{theorem}

Write $m=N-j$, $C_j=\prod_{i=0}^{m-1}i!\prod_{i=0}^{j-1}i!$ and
$\theta=q\,d/dq$. With columns ordered by increasing $s$, put
\begin{equation}\label{alt}
 \D_j(S;q)=\det\begin{pmatrix}
 (s^i)_{0\le i<m,\ s\in S}\\ (s^iq^s)_{0\le i<j,\ s\in S}
 \end{pmatrix}
 = C_j q^{\binom j2}(q-1)^{mj}F_j(q).
\end{equation}
We set $0^0=1$. To see the normalization, divide the ordinary
bialternant within each group by its Vandermonde before coalescence.
The rows become derivatives of orders $i$ divided by $i!$.
Changing to Euler derivatives at $z$ multiplies the diagonal entries
of this row transformation by $i!z^i$. The remaining cross differences
give $(q-1)^{mj}$. The resulting polynomial identity over $\Z$
can be reduced in every characteristic. At $q=1$ full coalescence gives
\[
 F_j(1)=\Delta(S)/\Delta(\{0,\ldots,N-1\}),\qquad
 \Delta(S)=\prod_{s<t,\ s,t\in S}(t-s).
\]
Under the theorem's hypotheses $N\le p$ in positive characteristic,
so these differences and all the factorials used here are units.
In particular $x\ne1$, and $F_0,F_N$ are nonzero at $x$.

\begin{proof}[Proof of Theorem~\ref{schur}]
Fix a vanishing index $j$. A left null vector in \eqref{alt} is a pair
of polynomials satisfying
\begin{equation}\label{relation}
 U(s)+x^s V(s)=0\quad(s\in S),\qquad \deg U<m,\quad\deg V<j .
\end{equation}
Neither component of a nonzero pair vanishes identically, by the
degree bounds. The determinant of two such pairs has degree at most
$N-2$ and vanishes at $N$ distinct nodes. Thus the pairs lie on one
line over the rational function field. Take a coprime polynomial
representative. Every polynomial pair on the line is its polynomial
multiple by B\'ezout's identity. At each node where this representative
fails the equation, multiply it by $Z-s$ once. The resulting pair
$(U,V)$ generates precisely the polynomial solutions on that line.
Write $\deg U=m-\alpha$, $\deg V=j-\beta$, with $\alpha,\beta\ge1$.

Changing the block sizes to $(m-i,j+i)$ preserves the relation for
$-\beta<i<\alpha$. At either endpoint, the determinant of any proposed
pair with $(U,V)$ still has degree at most $N-1$, so that pair must
be a multiple of $(U,V)$. One of the strict degree bounds forbids it.
Hence $u=j-\beta$ and $v=j+\alpha$.

\smallskip\noindent\emph{Order of vanishing.}
Keep the first block fixed and give the second block $h$ rows.
Let $L_h$ be the space of row relations. For $h\le j+\alpha$,
comparison with $(U,V)$ again gives degree at most $N-1$.
Counting allowable multipliers yields
\[
 \dim L_h=\max(0,\min(\alpha,\beta+h-j)).
\]
At $h=j+\alpha$ the matrix has full column rank, which persists
thereafter. To convert these ranks to orders, take the $j$-dimensional
space
\[
 W=\left\{\sum_{s\in S}w_s q^s:\ \sum_s w_s s^i=0,\ 0\le i<m\right\}.
\]
A constant column change using a basis of the first block's kernel
shows that $\D_j$ is a nonzero constant times the Euler Wronskian of
a basis of $W$. Choose a basis by elimination with increasing orders
$\nu_1<\cdots<\nu_j$ at $x$. All are less than $N$ because the first
$N$ Euler derivatives of the ambient monomials at $x$ form an invertible
matrix. Passing to ordinary derivatives changes the determinant by a
local unit. The leading coefficient after factoring out the orders
contains the Vandermonde of the $\nu_i$ in the falling factorial basis,
which is nonzero even when $N=p$. Thus, writing $W_{\ge h}$ for the
subspace of order at least $h$,
\[
 \ord_x\D_j=\sum_{i=1}^j(\nu_i-i+1)
 =\sum_{h=1}^N\big(\dim W_{\ge h}-(j-h)_+\big).
\]
For $h\le N$ the first $h$ Euler derivatives detect this subspace.
The matrix has $m+h$ rows and $N$ columns. Its left kernel is $L_h$
and its right kernel identifies with $W_{\ge h}$. Thus
$\dim W_{\ge h}=j-h+\dim L_h$, making the summand
$\dim L_h-(h-j)_+$.
For $h=j+i$ it counts pairs $0\le r<\alpha$, $0\le t<\beta$
with $r-t=i$, by the formula for $\dim L_h$ and full rank thereafter.
All such differences occur in the summation range. This gives
$\alpha\beta$ as claimed.

\smallskip\noindent\emph{Length of the run.}
For any positive integer $h$ with $x^h\ne1$, form
\[
 U(Z+h)V(Z)-x^hU(Z)V(Z+h).
\]
Its leading coefficient is $(1-x^h)\lc(U)\lc(V)$ and its degree is
$N-\alpha-\beta$. Each $s\in S$ with $s+h\in S$ is a distinct zero
by \eqref{relation}. Counting them gives the asserted bound.
Take $h=1$ for the interval count and maximize the product at fixed sum.

For sharpness in characteristic zero take $\lambda=(N-1,\ldots,0)$.
Dividing the Vandermonde of the squared variables by the original one
gives $\prod_{i<l}(x_i+x_l)$, hence a root at $-1$ of order $j(N-j)$
for $0<j<N$. Take $N=k$ and $j=\lfloor k/2\rfloor$ for each $k\ge2$.
For $k=1$ there is only a monomial.
\end{proof}

\section{Rectangles and reduction modulo a prime}
For $\lambda=(c^a,0^b)$ the exponent set and specialization are
\begin{equation}\label{rect}
 S=[0,b-1]\cup[b+c,N+c-1],\qquad F_j=q^{c(j-b)_+}P_j ,
\end{equation}
where intervals of nodes contain integers only. Indeed, in a
semistandard tableau of this shape the letters at most $j$ form a
shape $\lambda^{(j)}$. Successive shapes interlace,
$\lambda_i^{(j+1)}\ge\lambda_i^{(j)}\ge\lambda_{i+1}^{(j+1)}$,
since each new letter forms a horizontal strip. At level $j$ the
first $(j-b)_+$ rows have length $c$ by column strictness, and rows
beyond $\min(a,j)$ are empty. Set
$\pi_{i,i+b-j}=\lambda_i^{(j)}$ on the remaining rows.
The two inequalities are exactly weak decrease along rows and columns.
Restoring the forced lengths recovers the chain and hence the tableau.
Counting the letters at most $j$ proves \eqref{rect} including both ends.

The Vandermonde quotient at $1$ now cancels within each interval,
leaving $\prod_{i=0}^{b-1}\prod_{l=0}^{a-1}(b+c+l-i)/(b+l-i)=M$.
The full array gives the degree in \eqref{ends}. Trace zero forces the
southeast rectangle starting at the first cell on that diagonal to
vanish. The remaining box has dimensions as in \eqref{ends}.
Rotation by $180$ degrees and replacement of each entry by its
complement in $c$ give $L_j=A_{N-j}$.

By Theorem~\ref{schur} with $k=2$, all $P_j$ over $\C$ have simple
roots and neighbors share none, since $A_j>0$. We next distinguish
two ways these properties can fail after reduction.

\begin{proof}[Proof of Theorem~\ref{bad}]
Let $p>N$. Each interval is internally distinct modulo $p$.
Let $k$ count pairs $(s,t)$ from the first and second intervals
respectively with $s\equiv t\bmod p$. The pairs are disjoint.
The formula at $1$ gives $p\mid M$ exactly when $k>0$.
If $k=0$, the extreme terms in the expansion of $\D_j$ along its
bottom block select the smallest or largest $j$ nodes uniquely.
Both coefficients are products of nonzero Vandermondes up to sign.
Thus $P_j$ retains its degree and its nonzero constant term.
Theorem~\ref{schur} gives the required separability and coprimality.

Suppose $k>0$. Every pair of neighbors vanishes at $1$ modulo $p$,
so the resultant vanishes as well (including the constant endpoints).
If $k>\min(j,m)$ the larger block has more rows than the $N-k$
available residues, giving $P_j=0$ after reduction. Here $c\ge2$,
since for $c=1$ all nodes lie in $[0,N]$. Thus $d_j\ge2$ for each
interior index and its discriminant vanishes.

Otherwise delete all pairs to obtain $S'$. Over $\overline{\mathbb F}_p$
we have, up to a nonzero constant,
\[
 \D_j(S;q)=\prod_{(s,t)}(q^t-q^s)\,\D_{j-k}(S';q).
\]
Indeed subtract column $s$ from column $t$ and extract the indicated
factor. The new column is zero on top and a power column below.
In both blocks replace powers of degrees $k$ and higher by
$Z^i\prod_{(s,t)}(Z-s)$ for $i=0,1,\ldots$ in order. Expanding first
on the difference columns and then on their partners gives two
invertible Vandermondes. Every remaining column contributes a nonzero
constant from the common polynomial factor. Empty determinants equal $1$.

The remaining residues are distinct. By \eqref{alt} and the formula at
$1$ for the partition obtained by subtracting the staircase from the
decreasing nodes of $S'$, the residual order at $1$ is $(j-k)(m-k)$.
Consequently
\[
 \ord_1 P_j=\sum_{(s,t)}p^{v_p(t-s)}-k(N-k)
 \ge k(p-N+k)\ge2 .
\]
Here $q^t-q^s$ has order $p^{v_p(t-s)}$ by Frobenius.
A repeated finite root forces the discriminant of the original degree
to vanish even if the leading coefficient disappears, by homogenizing
to that degree and using the binary discriminant. Finally the largest
possible difference is $N+c-1$.
\end{proof}

\section{An endpoint identity and the recurrence}
We now work over $\C$ and prove Theorem~\ref{rec}. Fix an interior
index $j$ and a root $x$ of $P_j$. Then $x\ne0,1$. In this section
$B_k=\D_k(S;x)$, and $B_k^-,B_k^+$ refer to deleting $e=N+c-1$
or adjoining $e+1$, respectively, with the second block of size $k$.
Thus the row counts of the corresponding boxes are $a-1,a+1$.
Here $B_k$ is a determinant value, whereas $D_j$ is an absolute
discriminant. We write $f\eqs g$ when $f=\pm g$. Signs from row
and column permutations may vary between identities. We use this
notation only in products and quotients with nonzero denominators,
then take absolute values. No subtraction uses an unspecified sign.

\subsection{Two null vectors}
Let $T$ be the matrix defining $B_j$. Its determinant has a simple
zero as a function of $q$, so $T$ has corank one by the cofactor
formula for the derivative. Write the left null vector $l^{\mathsf T}$
using $U,V$ from \eqref{relation}, and put
\[
 H(Z)=\prod_{s\in S}(Z-s),\qquad w_s=V(s)/H'(s),\qquad
 \ell_U=[Z^{m-1}]U,\quad\ell_V=[Z^{j-1}]V .
\]
Lagrange interpolation gives
$\sum_s f(s)/H'(s)=[Z^{N-1}]f$ for $\deg f\le N-1$.
It follows that $Tw=0$, using $V$ for the top block and $-U$ for
the bottom. In particular $w\ne0$ since $\deg V<N$.
Write $\operatorname{adj}T=\kappa w l^{\mathsf T}$ with $\kappa\ne0$.
Differentiating the determinant gives
\begin{equation}\label{der}
 (\theta\D_j)(S;x)=\kappa\sum_s s x^s V(s)^2/H'(s)
 =-\kappa\ell_U\ell_V\ne0 ,
\end{equation}
where interpolation applies to $ZUV$. Both degrees therefore attain
their upper bounds.

\subsection{What the missing edge contributes}
The right endpoints of the two intervals are $e'=b-1$ and $e$.
By Theorem~\ref{schur} a simple root has degree deficits
$\alpha=\beta=1$ in Section 2, since their product is one.
The symbols $\ell_U,\ell_V$ denote leading coefficients.
The shift polynomial now has exactly as many
known zeros as its degree. Hence
\begin{equation}\label{sat}
 U(Z+1)V(Z)-xU(Z)V(Z+1)
 =(1-x)\ell_U\ell_V\prod_{s\in S\setminus\{e,e'\}}(Z-s).
\end{equation}
Set $G=U(e+1)+x^{e+1}V(e+1)$. Evaluating at $e$ and dividing
by $H'(e)$ yields
\begin{equation}\label{edge}
 w_e G=(1-x)\ell_U\ell_V/(e-e')=(1-x)\ell_U\ell_V/(a+c).
\end{equation}
In particular neither factor vanishes. The scalar $w_e$ describes
deleting a column, while $G$ measures the failure of the same
dependence at the new column.

The new top and bottom rows, restricted to the old columns, pair
with $w$ to give $\ell_V$ and $-\ell_U$ by interpolation.
Replacing the last row of one block by the next row of the other,
or deleting column $e$ and a last row, gives
\[
 B_{j+1}\eqs\kappa\ell_U^2,\quad B_{j-1}\eqs\kappa\ell_V^2,\qquad
 B_j^-\eqs\kappa w_e\ell_U,\quad B_{j-1}^-\eqs\kappa w_e\ell_V .
\]
For a bordered matrix with new row $r$, column $z$ and corner $t$,
its determinant is $t\det T-r\operatorname{adj}(T)z$.
Since $l^{\mathsf T}z=G$, this gives
$B_j^+\eqs\kappa G\ell_V$ and $B_{j+1}^+\eqs\kappa G\ell_U$.
These evaluations prove nonvanishing for both cross-box lists,
with the constant cases covered by the initial conditions.
Combining them with \eqref{der} and \eqref{edge} gives
\begin{align}
 (\theta\D_j)(S;x)^2 &\eqs B_{j-1}B_{j+1},\label{toda}\\
 B_{j+1}/B_{j-1}&\eqs (B_j^-/B_{j-1}^-)^2,\label{ratio}\\
 B_j^+B_j^-&\eqs B_{j+1}^+B_{j-1}^-
 \eqs \frac{1-x}{a+c}B_{j-1}B_{j+1}.\label{cross}
\end{align}
The first relation is the root evaluation of a Toda identity.
The other two transport it between boxes.

\subsection{Taking products without a monicity assumption}
For a box with $i$ rows and index $k$, denote the coefficient in
\eqref{alt} by $C_{i,k}$, its trace degree by $d_{i,k}$, and put
\[
 t_k=\binom k2+c(k-b)_+,\qquad f_{i,k}=k(i+b-k).
\]
Let $S_i$ be its exponent set and write $d=d_j$, $A=A_j$, $L=L_j$.
Taking the absolute product over the $d$ roots of $P_j$ gives
\begin{equation}\label{prod}
 \prod_{P_j(x)=0}|\D_k(S_i;x)|
 =C_{i,k}^d(A/L)^{t_k}(M/L)^{f_{i,k}}
 \frac{|\Res(P_j,P_{i,k})|}{L^{d_{i,k}}}.
\end{equation}
Indeed the products of $|x|$ and $|1-x|$ are $A/L$ and $M/L$,
and the last quotient is the defining product for the resultant.

First substitute \eqref{alt} and \eqref{rect} in \eqref{toda}.
Write $\delta_l=\mathbf1_{\{j=l\}}$. Since
$C_{a,j-1}C_{a,j+1}/C_{a,j}^2=jm$, we get
\[
 |(x-1)^2 x^2 P_j'(x)^2|
 =jm\,|x^{1+c\delta_b}P_{j-1}(x)P_{j+1}(x)|.
\]
Use $\prod|P_j'(x)|=D_j/L^{d-2}$ and
$d_{j-1}+d_{j+1}-2d=-c(\delta_a+\delta_b)$.
The resulting right side of \eqref{v} is
$M^2 A^{1-c\delta_b}L^{1-c\delta_a}D_j^2$.
Since $A_b=L_a=1$, this is exactly \eqref{v}.

For clarity we give the cancellation in the three remaining products.
For an array $g_{i,k}$ write $g_k=g_{a,k}$ and $g_k^\pm=g_{a\pm1,k}$.
After solving for the left sides of \eqref{r}--\eqref{y}, the three
exponent differences from \eqref{ratio} and \eqref{cross} are
\begin{align*}
 E_R(g)&=2(g_j^--g_{j-1}^-)-g_{j+1}+g_{j-1},\\
 E_X(g)&=g_{j-1}+g_{j+1}-g_j^+-g_j^-,\\
 E_Y(g)&=g_{j-1}+g_{j+1}-g_{j+1}^+-g_{j-1}^- .
\end{align*}
Apply these differences to $\log C$ and exponentiate. The three
factors before taking the $d$th power are $m/j,j,m$ respectively,
by cancellation of factorials. The last two also acquire $1/(a+c)$
from \eqref{cross}. The remaining factors are
$(A/L)^u(M/L)^w L^z$, with $u=E(t)$, $z=-E(d_{i,k})$ and
$w=E(f)$ plus one in the last two rows from $1-x$. Explicitly,
\[
\begin{array}{c|rrr}
 &u&w&z\\\hline
 R&-1-c\delta_b&0&c(\delta_a-\delta_b)\\
 X&1+c\delta_b&-1&c\delta_b\\
 Y&0&-1&c\delta_a
\end{array}
\]
For example $E_R(t)=2(t_j-t_{j-1})-(t_{j+1}-t_{j-1})$.
The table follows by using $(k-l)_+-(k-1-l)_+=\mathbf1_{\{k>l\}}$
and $\min(i,k)=k-(k-i)_+$. With $A_b=L_a=1$ the three factors
reduce to $L/A,A/M,L/M$. This proves \eqref{r}--\eqref{y}.
The endpoint initializations follow from the resultant of a constant
with a polynomial of degree $c$, completing Theorem~\ref{rec}.

\section{Dependence on the height}
\begin{corollary}
For fixed $a,b,j$, each of $R_j,X_{a,j},Y_{a,j},D_j^2$ in its
specified range has the form
\[
 K B^c\prod_{l=1}^{N-1}(c+l)^{u_l c+v_l}
\]
with integer $u_l,v_l$ and positive rational $K,B$ supported on
primes at most $N$.
\end{corollary}
\begin{proof}
The box counts in \eqref{ends} have this form with constant exponents
of $c+l$. Thus $M^c$ has affine exponents. Every other operation in
\eqref{r}--\eqref{v} is multiplication or division of previous entries
or insertion of a power with exponent $d_j$, linear in $c$, of a
fixed integer at most $N$ or of $a+c$. Induction on $a$ and then $j$
proves the claim, since $a\le N-1$.
\end{proof}
For $p>N$ at most one factor $c+l$ contributes. In particular if
$p\mid c+N-1$ and $v=v_p(c+N-1)$ then
\[
 v_p(R_j)=cv,\qquad v_p(D_j)=(c-1)v
\]
throughout their respective ranges. Indeed $v_p(M)=v$ and all
interior $A_j,L_j$ are units by \eqref{ends}. For $a>1$ the previous
row's cross-box factors are units by the corollary, since its largest
shift is $N-2$. For $a=1$ they are $1$. Now apply \eqref{r} and
\eqref{v}. For example this gives $7$ and $6$ for $(2,2,7)$ at $p=5$,
in contrast to the middle difference in the example of Section 1.

\subsection*{The other extreme difference}
If $p>N$ divides $h=c+1$, write $v=v_p(h)$,
$s_j=|j-b|$ and $t'_j=|j-a|$. Then
\begin{align*}
 v_p(D_j)/v&=h-N+(s_j-1)_++(t'_j-1)_+,\\
 v_p(R_j)/v&=h-N+1+\min(s_j,s_{j+1})+\min(t'_j,t'_{j+1}).
\end{align*}
To prove this, delete $b+c$ instead of $e$. This gives a smaller
box with $a-1$ rows and height $c+1$. The two deleted minors still
satisfy the cross-multiplied form of \eqref{ratio}, since both
contain the same component of the right null vector.

Both resultants with the smaller box in that relation are $p$-adic
units. Indeed only $b-1,b+c$ collide in the original set, so all
smaller-box traces have unit extreme coefficients and unit value at
$1$. If $a=1$ they are $1$. Otherwise at any root of a smaller-box
trace modulo $p$ we have simplicity by Theorem~\ref{schur}.
Write $k=j$ or $j-1$ for its index. Constant traces have no roots.
For an interior $k$ let $x$ be such a root and $S_*$ the smaller node
set. Put $d_*=b+c+1$. The degree count in \eqref{sat}, now using
the left neighbors, gives
\[
 U(Z-1)V(Z)-x^{-1}U(Z)V(Z-1)
 =(1-x^{-1})\ell_U\ell_V
 \prod_{s\in S_*\setminus\{0,d_*\}}(Z-s).
\]
At $Z=d_*$ the right side is nonzero by distinctness of the smaller
nodes and $x\ne0,1$. Since $d_*\in S_*$, the left side equals
$V(d_*)G_*$ with $G_*=U(d_*-1)+x^{d_*-1}V(d_*-1)$.
Thus $V(d_*)\ne0$ and the dependence fails at the added node.
This proves local coprimality there without assuming the restored
pair in Section 2 is globally coprime.
For $k=j$ append a top row, obtaining the factor
$\kappa G_*\ell_V$ up to sign. For $k=j-1$ append a bottom row,
obtaining $\kappa G_*\ell_U$. Both extensions have index $j$
and are nonzero, even though the new node collides modulo $p$.
There is no common root at infinity either. This proves the unit
claim and also justifies dividing by the deleted minors over $\C$.

We have $v_p(M)=v$ and
$v_p(A_j)=(1-\delta_b)v$, $v_p(L_j)=(1-\delta_a)v$ for interior
indices by \eqref{ends}. In the $R$ row of the exponent table,
the change of height adds $(k-b)_+$ to the smaller-box $t_k$
and $\min(a-1,k)-(k-b)_+$ to its degree. Thus $u$ increases by
$2\mathbf1_{\{j>b\}}$ and $z$ changes by
$-2(\mathbf1_{\{j<a\}}-\mathbf1_{\{j>b\}})$, with $w$ unchanged.
Writing $r_j=v_p(R_j)$ gives
\[
 r_j-r_{j-1}=(\operatorname{sgn}(j-b)+\operatorname{sgn}(j-a))v .
\]
The stated expression for $r_j$ has these differences and starts
at $cv$. Substitution in \eqref{v} gives the discriminant formula.

\section{Comparison with classical polynomial formulas}\label{jac}
We explain the scope of the preceding results by identifying the
continuous ensemble behind a trace. This section is independent of
the proofs above.

\subsection{A Jacobi average and an alternative simplicity proof}
Put $n=\min(a,b,j,N-j)$, $\alpha=|a-j|$, $\beta=|b-j|$ for
$1\le j<N$. With expectation taken on $[0,1]^n$ against the probability
density proportional to $\Delta(y)^2\prod_i y_i^\alpha(1-y_i)^\beta$,
one has
\begin{equation}\label{jue}
 P_j(q)/M=\mathbb E\prod_{i=1}^n(1+(q-1)y_i)^c .
\end{equation}
Here $\Delta(y)=\prod_{i<l}(y_l-y_i)$. To verify the identity,
let $E$ be a fixed rank $a$ orthogonal projection on $\C^N$ and
$Q$ a uniformly distributed rank $j$ orthogonal projection.
In the irreducible polynomial representation of highest weight
$(c^a)$ the matrix coefficient at the unit highest weight vector
is the $c$th power of the leading principal minor of size $a$.
Indeed take the $c$th tensor power of the wedge of the first $a$
coordinate vectors, choosing coordinates adapted to $E$.
By Schur's lemma, averaging the representation of $I+(q-1)Q$
gives a scalar with value its character divided by its dimension,
namely $F_j(q)/M$. Thus the averaged coefficient is the expectation
of $\det(I+(q-1)EQE|_{\operatorname{im}E})^c$.

The compression has $(a-j)_+$ forced zeros and $(a+j-N)_+$ forced
ones. For $a\le j$ and $a+j\le N$, the Jacobi law follows from
Collins \cite[Theorem 2.2]{Collins}. Interchanging the projections
preserves the nonzero eigenvalues, and complementing $Q$ sends $y$
to $1-y$. Complementing $E$ has the same effect on the interior
spectrum by interchange. These operations reduce the other cases
to the stated range and give the exponents above. Removing the forced
powers of $q$ proves \eqref{jue}.

Set $t=1/(1-q)$ and $H(t)=\mathbb E\prod_i(t-y_i)^c$.
Then $P_j/M=t^{-nc}H(t)$. Expanding both Vandermondes under the
integral shows that $H$ is a constant multiple of the Hankel
determinant for the weight $(y-t)^c y^\alpha(1-y)^\beta$.
Dai and Zhang \cite[Theorem 1.1]{DZ} show that
$\sigma=t(t-1)H'/H$ plus an affine function of $t$ satisfies
\[
 \sigma'[t(t-1)\sigma'']^2+
 \{2\sigma'(t\sigma'-\sigma)-(\sigma')^2-\nu_1\nu_2\nu_3\nu_4\}^2
 =\prod_{i=1}^4(\sigma'+\nu_i^2)
\]
for constants $\nu_i$. Their theorem assumes $\alpha,\beta>0$ and $t<0$.
For integer $c$, $H$ is polynomial in $t$ and its coefficients
are continuous down to zero exponents by dominated convergence.
The normalizing integral stays positive. Clearing powers of $H$,
the equation is a polynomial identity since it holds for all $t<0$.
Taking coefficient limits extends it to zero exponents and gives
the rational identity over $\C$. At a zero $z\ne0,1$ of multiplicity $m$,
the residue is $r=mz(z-1)$. The coefficient of $(t-z)^{-8}$ after
subtraction is $4z(z-1)r^3(r-z(z-1))$, forcing $m=1$.
This recovers complex simplicity. With \eqref{toda} it also recovers
coprimality of neighbors.

\subsection{Which discriminant is being evaluated?}
For $f$ of degree $d$ and leading coefficient $L$, our ordinary
discriminant before taking absolute values is
$(-1)^{\binom d2}L^{-1}\Res(f,f')$.
The resultant convention in \eqref{prod} agrees with
Ismail, Jang, Kim and Stanton \cite[Definitions 2.2 and 2.4]{IJKS}.
Their Definition 3.7 instead allows
\[
 (-1)^{\binom h2}\lc(T_1 f)^{-1}\Res(T_1 f,T_2 f),
 \qquad h=\deg(T_1 f).
\]
Their Theorems 4.3 and 4.5 and Corollary 4.6 treat linked polynomial
sequences and lowering operators. For Hahn polynomials the lattice
variable is shifted by one. For dual Hahn polynomials the lattice
is quadratic. Nikolova \cite[Theorem 4.1 and (35)--(36)]{Nik}
likewise evaluates difference resultants for continuous dual Hahn
and dual Hahn polynomials. A polynomial in the lattice position is
a different object from a generating polynomial in a weight parameter.
For instance, in a discrete ensemble with weights $w_s q^s$, the
partition function for $j$ particles is the determinant of the moments
$\sum_s s^{i+l}w_s q^s$ for $0\le i,l<j$. Differentiation in $q$
marks total position. It does not shift a lattice argument.

There is genuine overlap for $c=1$. In that case $H$ is the monic
shifted Jacobi polynomial of degree $n$ with weight
$y^\alpha(1-y)^\beta$. Indeed inserting $\prod(t-y_i)$ extends one
Vandermonde by a row at $t$, and integrating against $t^k$ for $k<n$
gives a determinant with duplicate moment rows. Since the change of
binary variables $t=1/(1-q)$ has determinant one in absolute value,
$D_j=M^{2n-2}|\disc H|$. Classical Jacobi formulas therefore apply.
In fact when $n$ rises by one between neighbors,
both weight exponents drop by one. The monic polynomial of smaller
degree is the derivative of the larger one divided by $n+1$.
This follows by integration by parts against the smaller-degree
weight, whose endpoint exponents are both positive. When $n$ rises
by one across a box extension, just one exponent drops by one.
The smaller-degree weight is then the larger-degree weight multiplied
by $y$ or $1-y$. These are instances of the linear and quadratic
measure modifications in \cite[Theorems 5.1 and 5.4]{IJKS}.

For $c>1$, the same Vandermonde expansion with $c$ distinct external
points $t_l$ gives the quotient
$\det[p_{n+k-1}(t_l)]_{l,k=1}^c/\Delta(t_1,\ldots,t_c)$,
where $p_i$ are the monic polynomials for the original Jacobi weight.
Indeed expand the extended Vandermonde in the monic orthogonal basis.
Orthogonality against the original Vandermonde retains precisely the
first $n$ columns for the integrated variables, with the normalization
canceled by expectation. Coalescence gives
\[
 H(t)=\det\left[\frac{p_{n+k-1}^{(l-1)}(t)}{(l-1)!}\right]_{l,k=1}^c .
\]
This is a Wronskian of degree $nc$. In particular, for even $c$ it
is strictly positive on the real axis, excluding an identification
with a single positive-measure real orthogonal polynomial of positive
degree in $t$. The degrees of adjacent traces differ by $0$ or $c$
in absolute value, whereas the linked pair in \cite[Theorem 4.3]{IJKS}
has degrees $d,d-1$.

There is another low-dimensional reduction. For $n=1$ the beta
integral gives
$P_j/M={}_2F_1(-c,\alpha+1;\alpha+\beta+2;1-q)$
by expanding the integrand. This is a Jacobi specialization with
parameters $\alpha+\beta+1,-c-\beta-1$ and argument $2q-1$,
up to a constant. The negative parameter precludes automatic use
of positive-weight assumptions.

Proposition 6.4 of \cite{IJKS} applies to $P_j,P'_j$ as it does
to every pair of degrees $d,d-1$. Its Hankel entries are coefficients
of the ratio of the reversed polynomials. Using this representation
still requires evaluating that determinant. Our evaluation uses the
changes of box size in \eqref{cross}.

\subsection{Fixed-order shifts and the endpoint factor}\label{fixed}
Write $F_{a,j}=F_j$ in \eqref{rect}. Dual Jacobi--Trudi expresses
it as the Toeplitz determinant of order $c$ with symbol
$z^{-a}(1+z)^m(1+qz)^j$, since the entries are elementary symmetric
functions of indices $a-r+s$. In \cite[(1.3), (2.4), (4.5)]{FW}
take size $c$, $t=q$, $\xi=0$, $2\mu=j$, $2\omega_1=m$ and
$2i\omega_2=a-b$. Their average is $q^{-cj/2}F_{a,j}$ with root
parameters $(c+1+m,c+j,-c,-a,-b)$. In contrast to the size shift
in \cite[(4.7)--(4.11)]{FW}, the three forward moves keep $c$ fixed.
\[
\begin{array}{c|c|c}
\text{new indices}&\text{symbol multiplier}&
 \text{change in root parameters}\\\hline
(a,j+1)&(1+qz)/(1+z)&(-1,1,0,0,0)\\
(a+1,j)&(1+z)/z&(1,0,0,-1,0)\\
(a+1,j+1)&(1+qz)/z&(0,1,0,-1,0)
\end{array}
\]
For related bilinear shifts see \cite[Propositions 5.7--5.8]{Witte}.
For equal numbers of characteristic polynomials in numerator and
denominator see \cite[Theorem 2.3]{ASW}. The latter concerns probability
ensembles. At a zero of the determinant we can work directly as follows.

Reverse the Toeplitz rows to get, up to sign, the Hankel determinant
for the following functional at a root $x$,
\[
 \mathcal L(f)=\operatorname{res}_{z=0} f(z)w(z)\,dz,\qquad
 w(z)=z^{-a-c}(1+z)^m(1+xz)^j .
\]
Simplicity gives corank one. A kernel polynomial $p$ has degree below $c$ and
$\mathcal L(pz^k)=0$ for $0\le k<c$. Put $O=0$, $A=-1$, $B=-1/x$
and $K_s=\mathcal L(p^2/(z-s))$. The derivatives of $p^2w$ and
$zp^2w$ have zero residue. Orthogonality cancels the terms containing
$p'$ or $p^2$, leaving
\[
 -(a+c)K_O+mK_A+jK_B=0,\qquad mK_A+(j/x)K_B=0.
\]
Thus $(a+c)K_O=j(1-1/x)K_B$. To see how this enters the shifts,
let $H_{uv}$ denote the determinant for the weight $w(z)(z-u)/(z-v)$.
In the column basis $1,(z-v)z^k$ for $0\le k<c-1$ the last $c-1$
columns become the original moment columns for $(z-u)z^k$.
Expanding in the first column using the rank-one adjugate
$\kappa pp^{\mathsf T}$ (with $p$ in coefficient form) gives
$H_{uv}\eqs(v-u)\kappa p(u)\mathcal L(p/(z-v))$.
Since $K_v=p(v)\mathcal L(p/(z-v))$ by polynomial division,
$H_{uv}H_{vu}\eqs(u-v)^2\kappa^2 K_uK_v$. Hence
\[
 (a+c)(x-1)H_{AO}H_{OA}\eqs jx H_{BA}H_{AB}.
\]
The reciprocal scalar factors $x^{\pm c}$ in the two within-box
shifts cancel. Thus the exponent at the origin gives the same
cross-box factor as \eqref{edge}.

\section{Further questions}
For fixed base dimensions, can the affine exponents in the height
formula be expressed directly in terms of the diagonal and the
difference between two nodes? The largest difference has a uniform
answer, while the middle difference in the $2\times2$ example already
distinguishes the diagonals.

For three intervals the shift polynomial at a simple root has $N-3$
prescribed zeros and degree $N-2$. One linear factor remains.
Can evaluations at two endpoints determine its contribution to
products over roots and produce a finite recurrence for that case?

\subsection*{Research and writing disclosure}
Wen Zhang guided the research, selected the results and organized
the review. OpenAI GPT-6.3 Astra in Codex was the primary system
used to discover the results, develop proofs, search the literature,
write verification code and draft and revise the manuscript.
Anthropic Claude Opus and a separate Codex agent independently
reviewed the arguments. Independent exact computations in Python
with SymPy checked selected cases.

\end{document}